\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Adaptive precision for spectral counting]{Adaptive precision and sharp spectral counting from noisy power traces}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Adaptive precision and sharp spectral counting from noisy power traces},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For complex spectra in the unit Schatten $p$ ball, $1\le p\le2$, the minimax total precision for counting outside radius $1/R$ across a fixed relative gap is of order $R^{2p}\log R$, even for randomized adaptive queries. A consecutive prefix of order $R^p$ with common bit precision of order $R^p\log R$ achieves this bound. We also obtain sharp bounds for relative gaps at most $R^{-16}$. We give a posteriori contour certificates. With noiseless data there is also a universal determining subsequence whose gaps tend to infinity and whose terms exceed any prescribed growth envelope. Applied to the short-time correspondence of OpenAI, the latter recovers all marked multiplicities on every cover.
\end{abstract}
\maketitle

\section{How many traces are needed?}
Let $\lambda$ be a finite or countable multiset of nonzero complex numbers satisfying
\begin{equation}\label{budget}
  \sum_\lambda|\lambda|^p\le1,\qquad 1\le p\le2.
\end{equation}
We observe $b_k=\sum_\lambda\lambda^k$, $k\ge2$. For an operator of Schatten norm at most one these are the power traces by Weyl's inequality and Lidskii's theorem \cite{Simon}. Algebraic multiplicities are included throughout. Conversely every such list is realized by a diagonal operator. We use reciprocal coordinates $z=1/\lambda$. The disk $|z|<R$ counts the eigenvalues outside $|\lambda|=1/R$.

The arithmetic motivation comes from OpenAI \cite[Sections 18--19]{IV}. Cyclic intersections of one correspondence yield exactly this kind of complex trace sequence. The full sequence determines the spectrum by meromorphic continuation. Here finite truncation, measurement errors and omission of almost all orders can be treated separately.

\begin{theorem}\label{resolution}
Fix $0<\eta<1$. Suppose $R\ge2$ and
\begin{equation}\label{gap}
 \big|1-R|\lambda|\big|\ge\eta
 \quad\text{for all }\lambda .
\end{equation}
There is a constant $C_\eta$, independent of $p$, with the following property. Set $N=\lceil C_\eta R^p\rceil$. From observations
$|\widehat b_k-b_k|\le R^{-2N}$ for $2\le k\le N$, one can determine exactly $\#\{|\lambda|>1/R\}$.
For fixed $\eta$ and $R\to\infty$ the orders $R^p$ for maximum consecutive order and $R^p\log R$ for uniform absolute precision in bits are both necessary in the worst case. The precision lower bound holds even with access to every order.
\end{theorem}

The precision convention concerns additive errors measured against the unit budget. The number of arithmetic operations and internal rounding precision are separate resources. The lower bounds allow arbitrary estimators, and the upper bound needs only polynomial coefficients and a winding number. No separation of the individual eigenvalues inside a counted cluster is required.

\section{A certificate on arbitrary contours}
Put $c_0=1$, $c_1=0$, and compute
\begin{equation}\label{newton}
 j c_j=-\sum_{k=2}^j\widehat b_k c_{j-k},\qquad
 P_N(z)=\sum_{j=0}^N c_j z^j.
\end{equation}
These are Newton recursions for a regularized determinant. For any $\rho>R>0$ and error bounds $\delta_k$ set
\[
 L_R=\sum_{k=2}^N\delta_k R^k/k,\quad
 E_N=\frac{e^{2\rho^p}(R/\rho)^{N+1}}{1-R/\rho}
  +\frac{e^{2\rho^p}}{1-R/\rho}(e^{L_R}-1).
\]

\begin{proposition}\label{certificate}
Let $\Gamma$ be a positively oriented Jordan contour inside the closed disk of radius $R$. If $\min_\Gamma|P_N|>E_N$, the number of reciprocal eigenvalues inside $\Gamma$ is the winding number of $P_N(\Gamma)$ about zero. The coefficient $2$ in both exponentials $e^{2\rho^p}$ can be replaced by $1/2$ for $p=2$. If some observations are noiseless, their terms simply disappear from $L_R$.
\end{proposition}

\begin{proof}
Use the entire product
\[
 D(z)=\prod_\lambda(1-z\lambda)e^{z\lambda}.
\]
The product converges normally by square summability. For every $w$,
\[
 \log |(1-w)e^w|\le |w|^2/2,\qquad
 \log |(1-w)e^w|\le 2|w|.
\]
The first follows by applying $\log u\le u-1$ to $|1-w|^2$, the second from the triangle inequality. Splitting at one gives $|D(z)|\le e^{2|z|^p}$. Near zero its logarithm is $-\sum_{k\ge2} b_k z^k/k$. Consequently $P_N$ is exactly the truncation to degree $N$ of $D(z)e^{H(z)}$ with $H(z)=-\sum_{k=2}^N(\widehat b_k-b_k)z^k/k$.

Cauchy's estimate at radius $\rho$ bounds the omitted tail of $D$ on $|z|\le R$ by the first term in $E_N$. In the norm $\|\sum a_j z^j\|_R=\sum |a_j|R^j$ we have $\|D\|_R\le e^{2\rho^p}/(1-R/\rho)$ by the same estimate. Submultiplicativity bounds the truncated perturbation $D(e^H-1)$ by the second term. Thus $\|P_N-D\|_{\infty,|z|\le R}\le E_N$. Rouch\'e's theorem proves the certificate.
\end{proof}

\begin{lemma}\label{detlower}
Suppose on a curve in $|z|\le R$ that $|1-z\lambda|\ge\eta$ for every $\lambda$. Then on the curve
\[
 |D(z)|\ge \exp(-K_\eta R^p),\qquad K_\eta=2+4\log(1/\eta).
\]
\end{lemma}
\begin{proof}
For $|w|\le1/2$ the negative log modulus of $(1-w)e^w$ is at most $|w|^2$ by the power series. For $|w|\ge1/2$ it is bounded by $\log(1/\eta)+|w|$ under the hypothesis. Use $1\le4|w|^p$ and $|w|\le2|w|^p$ in the second range, and sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{resolution}]
Take $\rho=2R$. With the stated precision, $L_R\le 2R^{-N}$ and $E_N\le 9e^{8R^p}2^{-N}$ for $N\ge2$. For example $C_\eta=(K_\eta+13)/\log 2$ makes $2E_N<e^{-K_\eta R^p}$. The minimum modulus test therefore passes by Lemma~\ref{detlower}. The argument also counts on every contour obeying its separation bound with the same data.

Conversely put $r=(1+\eta)/R$ and $m=\lfloor r^{-p}\rfloor$. Take all $m$th roots of unity multiplied by $r$, and compare this list with the empty one. Both obey \eqref{budget} and \eqref{gap}. Their counts differ by $m$, but the traces of orders $2,\ldots,m-1$ coincide. The difference at every order is at most $mr^m$ for $m\ge2$. At uniform noise level $mr^m/2$ the midpoint data are compatible with either count, and $-\log(mr^m/2)\asymp_\eta R^p\log R$ as $R\to\infty$. This also shows that the obstruction is present for conjugation-invariant lists.
\end{proof}

\section{The price of adaptive precision}

Approximate singular-value counting with access to the matrix is studied in \cite{MNS}. Here only complex power sums are available, with no bound on the dimension. Consider an oracle query $(k,b)$, $k\ge2$, $b$ a positive integer, returning a complex number within $2^{-b}$ of $b_k$ at charge $b$. The errors may be chosen adversarially, and an algorithm may choose orders and precisions after seeing the earlier replies. Charges concern measurement precision only.

\begin{theorem}\label{bitcost}
For fixed $0<\eta<1$ the minimax total charge for counting across \eqref{gap} is
\[
                \Theta_\eta(R^{2p}\log R).
\]
The lower bound holds for worst-case expected charge even for randomized adaptive procedures allowed error probability $1/3$ on each input. It also holds for estimating the count to additive error $c_\eta R^p$ with $c_\eta>0$ sufficiently small.
\end{theorem}
\begin{proof}
Theorem~\ref{resolution} gives the upper bound. Take $r=(1+\eta)/R$, $M=\lfloor r^{-p}\rfloor$. Against the empty input use every regular $m$-gon of radius $r$ with $M/2\le m\le M$. Its order $k$ response is zero unless $m\mid k$, in which case it is $mr^k$. Reply zero whenever permitted and otherwise give the true response. Couple the randomness to the all-zero transcript. Since the two success intervals are disjoint, with probability at least $1/3$ some query on this transcript forces a nonzero answer for the given $m$.

A single query can force this for at most $2k/M$ polygons by counting possible quotients $k/m$. If it forces any, it costs at least $k\log_2(1/r)-\log_2 M\ge c k\log R$ for large $R$. Thus on every transcript the number of polygons distinguished is at most $C$ times its charge divided by $M\log R$. Taking expectations gives the result. In particular one cannot avoid the total cost by requesting a high order divisible by many candidate periods.
\end{proof}

\section{Resolving a vanishing gap}

Optimizing the auxiliary contour as the gap closes changes the order of the required prefix. Write
\[
 m_0=R^p,\quad L=\log(1/\eta),\qquad
 A=m_0(1+L/\log(e+L)).
\]
Let $N_*$ be the least prefix length (highest order) sufficient with noiseless observations, and $b_*$ the least common precision in bits sufficient with all orders available.

\begin{theorem}\label{fine}
Uniformly for $R$ sufficiently large and $0<\eta<1$,
\[
 N_*\le CA,\qquad b_*\le C(A\log R+m_0 L).
\]
The upper bounds hold simultaneously. If $\eta\le R^{-16}$ both bounds are optimal up to absolute factors. The lower examples are finite conjugation-invariant lists.
\end{theorem}
\begin{proof}
Take $\rho/R=2+\sqrt L$. In the first term of $E_N$, $2\rho^p\le C_1m_0(1+L)$ and $\log(\rho/R)\ge c\log(e+L)$. Taking $N=\lceil C_2 A\rceil$ makes this term less than $\exp(-K_\eta m_0)/4$ by Lemma~\ref{detlower}. The common error $R^{-N}\exp(-C_3 m_0(1+L))$ makes the second term smaller than the same bound since $\sum_{k=2}^N R^{k-N}/k\le2$. This proves both assertions on the upper side.

For the converse work in coordinates $z=R\lambda$. Take
\[
 m=\lfloor m_0/32\rfloor,\quad
 q=\left\lfloor\frac{L}{20\log L}\right\rfloor,\quad
 N=m(q+1),\quad u=16m^2\eta,\quad a=1-u .
\]
Compare the roots of the two monic polynomials
\[
 P(z)=z^{mq}(z-a)^m,\qquad
 P(z)-c,\quad c=(1+2\eta)^{mq}(u+2\eta)^m,
\]
discarding zeros. We have $qu=o(1)$ and $c^{1/m}\le 2u\le e^{-L/2}$ uniformly as $R\to\infty$. On $|z|=1/q$, $|P(z)|^{1/m}\ge q^{-q}/2>2u$, and on $|z|=2$ it is also greater than $2u$. Thus $mq$ roots of the second list have modulus below $1/q$ and the other $m$ have modulus below two. Their total $p$-power is at most $5m$. Scaling back gives \eqref{budget} for both lists.

The first list has count zero. The second has the positive root $1+2\eta$. We verify clearance for all other roots. If $|z|\ge1-\eta$, write $w=z-a$. Then
\[
 |w|\le(u+2\eta)((1+2\eta)/(1-\eta))^q\le u+3\eta .
\]
The last inequality uses $qu=o(1)$. If $w$ is positive, monotonicity gives the root already exhibited. Otherwise conjugate if necessary and put $\theta=\arg w\in(0,\pi]$. Since $0\le\arg z\le 3u\theta$ for large $R$, the phase equation gives
$2\pi\le m(\theta+q\arg z)\le2m\theta$.
But $|w|\ge u-\eta$, and hence
\[
 (a+|w|)-|z|=\frac{2a|w|(1-\cos\theta)}{a+|w|+|z|}
 \ge \frac{u}{2m^2}>4\eta .
\]
Here $1-\cos\theta\ge2\theta^2/\pi^2$. This contradicts $|z|\ge1-\eta$. Thus the count changes by one across a clear annulus.

Newton's identities give agreement through order $N-1$. For the precision obstruction put $x=1/z$. The log ratio of the reversed polynomials is
\[
 \log\left(1-\frac{cx^N}{(1-ax)^m}\right).
\]
On $|x|=1/2$ its absolute value is at most $2c$. By coefficient estimation the differences of the original power traces for $k\ge N$ are at most $2kc(2/R)^k$. Their supremum is at most $\exp[-c_4(mL+N\log R)]$. The same midpoint transcript now defeats all orders at any smaller precision than the asserted lower order. Since $N\asymp A$, the proof is complete.
\end{proof}

\section{A sparse uniqueness set}
Infinite noiseless data behave differently. A fixed stride loses angles and can even lose an entire signed difference of spectra. For example traces at multiples of $d$ agree for $\lambda$ and $\lambda e^{2\pi i/d}$. The next construction permits arbitrarily low sampling density.

\begin{theorem}\label{sparse}
Given any increasing sequence of positive integers $M_j$, there are indices $2\le k_1<k_2<\cdots$ with $k_j\ge M_j$ and $k_{j+1}-k_j\to\infty$ such that the $b_{k_j}$ determine every square-summable complex multiset off zero, including multiplicities. Even differences of order $o(c^{k_j})$ for every $c>0$ imply equality.
\end{theorem}
\begin{proof}
In stage $s=1,2,\ldots$ take for each stride $d=s,\ldots,2s$ one block of $s$ terms in arithmetic progression with difference $d$. Start each block sufficiently far out to meet the envelope for its last index already at its first term and to leave a gap at least $s$.

Suppose two distinct lists are given. Cancel common entries and let $r>0$ be the largest remaining modulus. By square summability there are finitely many distinct entries $r u_l$ there, $1\le l\le h$, with signed multiplicities $a_l\ne0$, and the smaller moduli are bounded by some $r'<r$. After division by $r^k$ their contribution is $O((r'/r)^{k-2})$ with a list-dependent constant. Hence on the selected indices
\[
 \sum_{l=1}^h a_l u_l^k\longrightarrow0 .
\]
There exist strides $d\in[s,2s]$ for all large $s$ such that the $u_l^d$ are uniformly separated. To see this take the compact group generated topologically by $u=(u_1,\ldots,u_h)$ in the torus. In a neighborhood $V$ of $u$ all coordinates remain separated. The translates $u^{-j}V$, $j\in\Z$, cover the group by density, and finitely many suffice. Apply this to $u^{\lfloor3s/2\rfloor}$. For $h=1$ any stride works.

On the first $h$ terms of the selected block starting at $K$, the equations have Vandermonde matrix $((u_l^d)^i)_{0\le i<h,1\le l\le h}$ acting on $(a_lu_l^K)_l$. Its inverse is bounded uniformly by separation. The result tending to zero contradicts the fixed positive moduli of the coordinates.
\end{proof}

\section{Cyclic intersections and the cost of a measurement}
For the profile $P$ of \cite[Section 19]{IV}, the two even scalars $\mu,\nu$ are known. The trace identity of \cite[Theorem 18.6]{IV} gives
\[
 b_k=\mu^k+\nu^k-I_k(P)
 =\sum_{\rho,t} d_\rho m_\rho(t)
       \left(a_\rho i^{s_\rho}L(t)\right)^k.
\]
Here $\rho$ is a marked compact type, $d_\rho$ its dimension, $t$ the time frequency and $m_\rho(t)$ its multiplicity. The multiplier is trace class. The three disjoint sectors identify $s_\rho\in\{-1,0,1\}$. Within each, the strictly increasing argument of $L$ identifies the frequency, and the magnitude then determines the compact orbit. The sign distinguishes dual members.

\begin{corollary}\label{application}
For every positive support radius and every growth envelope as in Theorem~\ref{sparse}, the corresponding selected cyclic intersections of one profile determine all marked harmonic multiplicities, hence the spectra on every number field cover. Given a trace-norm bound $B>0$, Theorem~\ref{resolution} applies at $p=1$ to the scaled data $b_k/B^k$. It counts the total dimension in every separated reciprocal region of the scaled multiplier.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{sparse} to the trace identity. Divide the multiplicity of an identified multiplier by $d_\rho$. The cover assertion follows by restriction of compact types as in \cite[Section 19]{IV}. Scaling the trace norm gives \eqref{budget}.
\end{proof}
For an isolated type of known dimension one can divide the finite contour count by that dimension as well. The general minimax obstruction uses arbitrary normal operators. The arithmetic multiplier has additional restrictions on its arguments, so only the upper bounds require transfer to this application.

\section{Exact arithmetic for real data}
A convenient implementation of Proposition~\ref{certificate} on a circle uses a Schur recursion \cite{Marden}. Scale the circle to radius one. For a real polynomial $Q$ of degree $n$ set $Q^*(z)=z^nQ(1/z)$. If the constant coefficient dominates the leading coefficient in modulus, subtract $cQ^*$ with $c$ the leading-to-constant ratio. This reduces degree. If the reduced polynomial has minimum modulus at least $m>0$ on the circle, the previous one has minimum at least $m/(1+|c|)$ and the zero counts agree by Rouch\'e. For the opposite inequality reverse first and complement the count in $n$. At a tie one may instead evaluate on short arcs with a derivative error bound. The accompanying rational routine reports inconclusive at a tie or insufficient precision. Such a report concerns the test, not the uniqueness of the spectrum.

\section*{Can one combine the trace measurements?}
The regular polygons in Theorem~\ref{bitcost} hide from all orders
outside an arithmetic progression. A single polynomial can meet all
these progressions. Consider queries $(f,b)$ of charge $b$ returning
$\sum_\lambda f(\lambda)$ to absolute error $2^{-b}$, where $f$ is any
complex polynomial with
\[
 f(0)=f'(0)=0,\qquad \max_{|z|\le1}|f(z)|\le1 .
\]
Degree and the choice of coefficients are free. This keeps the scale
of \eqref{budget} while allowing coherent combinations of the data.

\begin{slateconjecture}
For fixed $0<\eta<1$ and $1\le p\le2$, counting across \eqref{gap}
under \eqref{budget} still requires worst-case expected charge
$\Omega_{\eta,p}(R^{2p}\log R)$ as $R\to\infty$, even with adaptive
polynomial queries and randomization allowing probability of error
at most $1/3$ on every input against adversarial replies.
\end{slateconjecture}

\begin{slatequestion}
For the original power queries, what is the minimax expected charge
in this error model uniformly over $0<\eta\le R^{-16}$? In particular,
is the product $A(A\log R+m_0 L)$ suggested by Theorem~\ref{fine}
necessary, or can a small fraction of the orders carry the cost of
resolving a narrow gap?
\end{slatequestion}

\pagebreak[3]
\begin{slatequestion}
Let $K\subseteq\{2,3,\ldots\}$ be infinite. Suppose that for every
pair of finite multisets off zero, trace differences $o(c^k)$ along
$K$ for every $c>0$ force equality. Does the same implication hold
for every pair of square-summable multisets? In Theorem~\ref{sparse}
the leading circle can be isolated despite interference from smaller
radii. The issue here is whether the finite test alone guarantees
such separation.
\end{slatequestion}

\end{document}